\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array,tabularx}
\usepackage{algorithm,algpseudocode}
\usepackage{tikz}
\usetikzlibrary{shapes.geometric,positioning,calc}
\usepackage{xcolor}
\definecolor{ink}{HTML}{16485E}
\definecolor{sea}{HTML}{00685D}
\usepackage[colorlinks,linkcolor=ink,citecolor=sea,urlcolor=ink]{hyperref}
\usepackage{float}
\usepackage{microtype}
\usepackage{placeins}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{consequence}{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\cl}{\operatorname{cl}}
\newcommand{\inn}{\operatorname{in}_F}
\newcommand{\out}{\operatorname{out}_{F,r}}
\newcommand{\cross}{\pitchfork}

\newcommand{\exOK}{6}\newcommand{\exFAIL}{9}
\newcommand{\valTotal}{125{,}239}
\newcommand{\gridRuns}{486}\newcommand{\gridMax}{14.1}

\makeatletter
\def\ps@preprint{
  \def\@oddhead{\vbox{\hbox to\textwidth{\small\scshape
    Recognition and reconstruction of 1-Dollo phylogenies\hfil\normalfont\small\thepage}
    \vskip4pt\hrule height.35pt}}
  \let\@evenhead\@oddhead
  \let\@oddfoot\@empty\let\@evenfoot\@empty}
\makeatother
\title{\bfseries\Large Polynomial-Time Recognition and Reconstruction\\
of Unrestricted 1-Dollo Phylogenies\\[4pt]
\normalfont\large via Forced-Clade Closure and Laminar Grafting}
\author{}
\date{\vspace{-1.6em}\normalsize December 2026}
\hypersetup{pdfauthor={},pdfcreator={},pdfproducer={}}
\newcommand{\PalomarID}{}

\begin{document}
\maketitle

\begin{abstract}
The 1-Dollo problem studied by Feng and El-Kebir asks for a rooted tree explaining
a complete binary matrix when each character starts at zero and can be gained
at most once and subsequently lost at most once. They leave the complexity of unrestricted
branching open. Bonizzoni and coauthors claim a polynomial algorithm in an
earlier preprint. We give an independent polynomial-time algorithm that
constructs a tree or certifies that none exists.

A clade consists of all leaves below a vertex. Each nonempty set of carriers
is a clade with at most one smaller clade removed. Which clades
can we choose without backtracking? If the observed set $S$ and a clade $F$
overlap without either containing the other, the gain must occur on $S\cup F$
and the loss on $F\setminus S$. We prove that on a feasible input, any family
of nonempty sets closed under this rule extends to a solution if its members
are pairwise nested or disjoint. The proof grafts the chosen clades into an
existing solution. It follows, under the same feasibility assumption, that prescribed clades can coexist precisely when
each can occur individually and every pair can occur together.

For $m$ taxa and $n'$ distinct columns, the algorithm uses $O(m^3(m+n'))$
operations on $m$-bit sets after deduplication. We also treat mixed event
rules and test whether a loss is unavoidable. Lean~4 verifies the extension
criteria, tree reconstruction and polynomial bounds on trials and compatibility
checks. If the cached search returns no hierarchy, Lean proves that no tree
explains the data and that a refutation exists with at most $2m$ steps per
crossing trace. We analyse the remaining implementation costs separately.
\end{abstract}

\section{Introduction}

If two tumour cells carry a mutation and a third does not, did the third
cell branch off before the mutation arose, or did its lineage lose the mutation?
A deletion, for example, can remove a previously acquired mutation.
The 1-Dollo model allows one such loss per character after a single gain.
Also called persistent perfect phylogeny \cite{bonizzoni2012persistent}, it
underlies methods for reconstructing tumour histories from single cells
\cite{ciccolella2021sasc,elkebir2018sphyr}.

\paragraph{Problem.}
The rows of a complete binary matrix $B\in\{0,1\}^{m\times n}$ are the taxa
$X=\{1,\ldots,m\}$. Its columns are characters. The \emph{support}
$S_c=\{i:B_{ic}=1\}$ lists the taxa carrying character $c$.
We allow repeated rows and columns, $m\ge 1$ and $n\ge 0$, with no errors
or missing entries.

The \emph{1-Dollo problem} (1DP) asks us to construct a rooted tree or show
that none exists. Each vertex carries a binary vector of length $n$.
The root carries $0^n$, and each taxon has a distinct leaf labelled by its row.
Across the entire tree, each character can change from $0$ to $1$ on at most
one edge and from $1$ to $0$ on at most one edge below it.\footnote{Problem~1
of \cite{feng2025dolphyin} also requires each leaf to match its parent
(Definition~1(iii)). Attach a new leaf with the same label to each old leaf
and move the taxon there. This introduces no change of state.}

\paragraph{What a loss hides.}
Without losses, every nonempty support is a clade. Two clades must be
nested or disjoint. With losses, even $\{1,2\}$ and $\{1,3\}$ are possible
on the same tree. Gain both characters in the common ancestor of the
three taxa, then lose one in taxon $3$ and the other in taxon $2$.
A matrix admitting a tree is \emph{feasible} (YES), otherwise it is a NO instance.
\paragraph{Prior work.}
With no losses, complete data admit a linear-time perfect phylogeny test
\cite{gusfield1991}. Missing entries lead to incomplete directed perfect
phylogeny \cite{peer2004incomplete}. For one loss, Bonizzoni and coauthors
developed exact algorithms and polynomial special cases
\cite{bonizzoni2012persistent,bonizzoni2014constrained,bonizzoni2017colored},
including maximal incidence graphs \cite{bonizzoni2025maximal}.
Feng and El-Kebir \cite{feng2025dolphyin,feng2026} characterise linear trees
by the consecutive-ones property \cite{booth1976}. Their decomposition for
branching trees leads to exponential search. They describe the general
complexity question as open. An earlier preprint by Bonizzoni, Della Vedova,
Soto Gomez and Trucco \cite{bonizzoni2016pp} claims a polynomial algorithm
using red--black graphs and maximal characters. Section~\ref{sec:related}
compares the two formulations with ours.
\paragraph{Results and proof strategy.}
\begin{enumerate}
\item \textbf{Why greedy choices work.} A support that overlaps a chosen
clade without being nested with it fixes both events (Lemma~\ref{lem:forcing}).
For the other supports, we can rearrange the tree to insert the clade
(Lemma~\ref{lem:graft}). Together these facts tell us exactly when we can
keep a tentative choice on a feasible input (Theorem~\ref{thm:safe}).
\item \textbf{Recognition and reconstruction.} Start with the singletons and
$X$. Try joining two siblings and keep the first union whose consequences
remain nested or disjoint (Theorem~\ref{thm:main}). Rejections remain valid
(Lemma~\ref{lem:mono}), giving a polynomial time bound (Theorem~\ref{thm:time})
and checkable certificates of failure (Proposition~\ref{prop:cert}).
\item \textbf{Further constraints.} A character with nonempty support can avoid loss exactly
when its support can itself be a clade. We show how to test one or several
such requirements (Corollaries~\ref{cor:seeds} and~\ref{cor:pairwise}).
The same construction accommodates characters present at the root and
characters gained twice without loss (Theorem~\ref{thm:mixed}).
\end{enumerate}
Section~\ref{sec:exp} separates the Lean proofs from the implementation and experimental checks.

\section{Clade-difference formulation}\label{sec:form}

A \emph{hierarchy} on $X$ is a family $H$ of nonempty subsets of $X$ that contains $X$ and every singleton
and is \emph{laminar}, meaning that any two members are nested or disjoint.
We call its members \emph{clades}. In a tree these are the descendant leaf
sets of the vertices. Two sets are \emph{compatible} if they are
nested or disjoint. A set $S$ \emph{crosses} $F$, written $S\cross F$, if $S\cap F$, $S\setminus F$ and
$F\setminus S$ are all nonempty.

\begin{definition}
A family $H$ of subsets of $X$ \emph{Dollo-covers} a set $S$ if $S=\emptyset$, or $S\in H$, or $S=G\setminus D$ for some
$G,D\in H$ with $D\subseteq G$. For a nonempty difference, $G$ is the
\emph{gain clade} and $D$ the \emph{loss clade}.
\end{definition}

\begin{lemma}[clade-difference form]\label{lem:form}
$B$ admits a 1-Dollo phylogeny if and only if some hierarchy on $X$ Dollo-covers every support $S_c$.
Given the hierarchy as an inclusion tree and the chosen cover of each column,
translation to an edge-event list takes $O(m+n)$ time.
\end{lemma}
\begin{proof}
($\Rightarrow$) For each tree vertex, take the set of taxa below it. These sets form a hierarchy, which
contains the singletons because taxa are leaves. If $c$ is gained on the edge into $u$ and possibly lost on
the edge into a descendant $w$, then a leaf has state $1$ exactly when it lies below $u$ and not below $w$.
Hence $S_c=L(u)\setminus L(w)$ or $S_c=L(u)$; if $c$ is never gained, $S_c=\emptyset$.
($\Leftarrow$) Make each clade other than $X$ a child of its smallest
strict superset in $H$. This parent is unique because all clades containing
a given taxon are nested. The singletons are the leaves. Place a new
all-zero root above $X$. The extra edge lets us gain a character
present in every taxon. The children of a nonsingleton clade partition it:
the singletons cover it and distinct maximal proper subclades are disjoint. Thus the
descendants are exactly the specified taxa. Ignore empty supports. For $S_c\in H$, gain $c$ on the edge into $S_c$. Otherwise
$S_c=G\setminus D$ with $D\subsetneq G$, and we gain on the edge into $G$ and lose on the edge into $D$.
Each nonempty column then has one gain and at most one later loss, and leaf $\{i\}$ carries state $1$ at $c$ iff
$i\in S_c$. Each nonsingleton has at least two children, so there are at most $m-1$
nonsingletons. Emit the edges once and append at most two events per column.
Writing full genotype vectors at every node instead takes $O(m(n+1))$ time.
\end{proof}

Equivalently, the problem asks for sets $L_c\subseteq X\setminus S_c$ such that the family
\[
 \{S_c\cup L_c:1\le c\le n\}\ \cup\ \{L_c:1\le c\le n\}
\]
is
laminar (gain clade $S_c\cup L_c$, loss clade $L_c$). This is the persistent-completion view
\cite{bonizzoni2012persistent}, and we use it as an independent oracle in Section~\ref{sec:exp}. A hierarchy has at
most $2m-1$ members, so a YES witness has $O(m^2+n\log(m+1))$ bits and 1DP is in NP.
The size bound also holds for a partial laminar family of nonempty subsets
of $X$, since we can add $X$ and the singletons without creating a crossing.

\section{Forcing and grafting}\label{sec:core}

Suppose we tentatively put a clade $F$ in the tree. A support crossing $F$
has carriers both inside and outside $F$, so the gain must be above $F$.
Some leaves inside $F$ lack the character. The single loss must account
for all of them. This leaves no freedom in either event.

\begin{lemma}[forcing]\label{lem:forcing}
Let $H$ be a laminar family that Dollo-covers $S$. Suppose $F\in H$ and $S\cross F$. Then $S\cup F\in H$ and
$F\setminus S\in H$. More precisely, the only cover is $S=(S\cup F)\setminus(F\setminus S)$.
\end{lemma}
\begin{proof}
$S\notin H$, because $S$ crosses a member of a laminar family. Hence $S=G\setminus D$ with $D\subseteq G$
and $G,D\in H$. The set $G\supseteq S$ meets $F$, so $G$ and $F$ are nested. $G\subseteq F$ would give
$S\subseteq F$, so $F\subseteq G$. Then $F\setminus S\subseteq G\setminus S=D$, so $D$ meets $F$.
$F\subseteq D$ would give $S\cap F=\emptyset$, so $D\subseteq F$. Since $D\cap S=\emptyset$, we get
$D=F\setminus S$, and then $G=S\cup D=S\cup F$.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,x=1cm,y=1cm]
\fill[sea!12] (0,0) rectangle (6.6,0.86);
\fill[black!7] (6.6,0) rectangle (9.9,0.86);
\draw[ink,thick] (0,0) rectangle (9.9,0.86);
\draw[dashed] (3.3,0) -- (3.3,0.86);
\draw[ink] (6.6,0) -- (6.6,0.86);
\node at (1.65,0.43) {$S\setminus F$};
\node at (4.95,0.43) {$S\cap F$};
\node at (8.25,0.43) {$F\setminus S$};
\draw[ink,thick] (0,1) |- (4.95,1.16) -| (9.9,1);
\node[above,ink] at (4.95,1.16) {Gain clade $G=S\cup F$};
\draw[sea,thick] (0,-0.12) |- (3.3,-0.28) -| (6.6,-0.12);
\node[below,sea] at (3.3,-0.28) {Observed support $S$};
\draw[thick] (6.68,-0.12) |- (8.29,-0.28) -| (9.9,-0.12);
\node[below] at (8.29,-0.28) {Loss clade $D=F\setminus S$};
\draw[ink,thick] (3.3,-0.91) |- (6.6,-1.07) -| (9.9,-0.91);
\node[below,ink] at (6.6,-1.07) {Known clade $F$};
\end{tikzpicture}
\caption{Forcing in Lemma~\ref{lem:forcing}. The three regions are nonempty.
The gain spans all three. The loss removes exactly the last one. Neither
$S\setminus F$ nor $S\cap F$ needs to be a clade.}
\label{fig:forcing}
\end{figure}

Fix the support family $\mathcal S=\{S_c:1\le c\le n\}$. A family $H$ is \emph{closed} if $S\cup F,\ F\setminus S\in H$
whenever $S\in\mathcal S$, $F\in H$ and $S\cross F$. Let $\cl(\mathcal F)$ be the least closed family
containing $\mathcal F$.

\begin{corollary}\label{cor:dichotomy}
If $H$ is closed, every support is either Dollo-covered by $H$ or compatible with every member of $H$.
\end{corollary}
\begin{proof}
If $S\cross F$ for some $F\in H$, then $S=(S\cup F)\setminus(F\setminus S)$ with both sets in $H$.
\end{proof}

What about a support that crosses none of our chosen clades? We can
preserve its explanation while making room for a new clade $F$.
Keep the branching pattern inside $F$, and let one representative $r$
stand for the entire group in the rest of the tree. Figure~\ref{fig:graft}
shows how to put the two pieces back together.

\begin{lemma}[grafting]\label{lem:graft}
Let a hierarchy $T$ on $X$ Dollo-cover a family $\mathcal S'$ of supports, and let $\emptyset\ne F\subseteq X$ be compatible
with every member of $\mathcal S'$. Then a hierarchy $T'$ Dollo-covers $\mathcal S'$, contains $F$, and
contains every member of $T$ that is compatible with $F$.
\end{lemma}
\begin{proof}
Choose $r\in F$. Restrict $T$ first to $F$ and separately to
$(X\setminus F)\cup\{r\}$. Replace the leaf $r$ in the second tree by
the first tree. To see what happens to each old clade $A$, let
$\pi:X\to X$ send all of $F$ to $r$ and fix the other taxa. The two maps are
\[
 \inn(A)=A\cap F,\qquad
 \out(A)=\pi^{-1}(A)=
 \begin{cases}
 A\cup F & r\in A,\\
 A\setminus F & r\notin A.
 \end{cases}
\]
Take $T'$ to consist of $F$ and all nonempty images of clades of $T$.
Both maps are inverse images, the first under the inclusion $F\hookrightarrow X$
and the second under $\pi$. They preserve inclusion, disjointness and differences. Within each image
the clades remain laminar. Across images, an inner set lies in $F$ while an outer
set contains $F$ or misses it. Every old clade compatible with $F$ survives:
the inner map fixes subsets of $F$ and the outer map fixes supersets and disjoint
sets. In particular, $X$ and the singletons survive.

For each nonempty support $S\in\mathcal S'$, choose $p=\inn$ if
$S\subseteq F$. Otherwise $S$ contains or misses $F$, so choose $p=\out$.
In either case $p(S)=S$. Applying this same map to both clades gives
\[
 S=G\setminus D \quad\Longrightarrow\quad S=p(S)=p(G)\setminus p(D).
\]
$p(G)$ is nonempty. If
$p(D)$ is empty the gain clade alone suffices. A one-clade cover survives directly, and empty supports need no clades.
\end{proof}

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  tax/.style={inner sep=1pt,minimum size=5mm},
  member/.style={tax,fill=sea!12,text=sea,rounded corners=1pt},
  rep/.style={tax,circle,draw=sea,thick,text=sea,fill=sea!12},
  paneltitle/.style={font=\small\bfseries,text=ink}]
\node[paneltitle] at (1.8,0.48) {1. Start with $T$};
\node[paneltitle] at (7.05,0.48) {2. Restrict twice};
\node[paneltitle] at (12.3,0.48) {3. Replace $r$};
\draw[ink,thick] (1.65,0) -- (1.65,-0.42) -| (0.45,-1.16)
      (1.65,-0.42) -| (2.7,-0.98)
      (0,-3.12) |- (0.45,-1.16) -| (0.9,-3.12)
      (1.8,-3.12) |- (2.7,-0.98) -| (3.15,-1.92)
      (2.7,-3.12) |- (3.15,-1.92) -| (3.6,-3.12);
\foreach \x/\lab/\sty in {0/r/rep,0.9/a/tax,1.8/b/member,2.7/c/tax,3.6/d/member}
 \node[\sty] at (\x,-3.32) {$\lab$};
\node[sea] at (1.8,-3.97) {$F=\{r,b,d\}$};
\draw[sea,thick] (6.7,0) -- (6.7,-0.25) -| (6,-1.13)
  (6.7,-0.25) -| (7.35,-0.68)
  (6.9,-1.13) |- (7.35,-0.68) -| (7.8,-1.13);
\node[rep] at (6,-1.34) {$r$};
\node[member] at (6.9,-1.34) {$b$};
\node[member] at (7.8,-1.34) {$d$};
\node[right,sea] at (8.05,-0.63) {inner};
\draw[ink,thick] (7.1,-1.91) -- (7.1,-2.16) -| (7.8,-3.12)
 (7.1,-2.16) -| (6.45,-2.64)
 (6,-3.12) |- (6.45,-2.64) -| (6.9,-3.12);
\node[rep] at (6,-3.32) {$r$};
\node[tax] at (6.9,-3.32) {$a$};
\node[tax] at (7.8,-3.32) {$c$};
\node[right,ink] at (8.05,-2.6) {outer};
\draw[ink,thick] (12.8,0) -- (12.8,-0.42) -| (14.1,-3.12)
 (12.8,-0.42) -| (12.15,-1.06)
 (12.15,-1.06) -| (13.2,-3.12)
 (12.15,-1.06) -| (11.15,-1.34);
\filldraw[fill=sea!9,draw=sea!50,rounded corners] (9.90,-1.34) rectangle (12.80,-3.74);
\draw[sea,very thick] (11.15,-1.34) -- (11.15,-1.88) -| (10.5,-3.12)
 (11.15,-1.88) -| (11.85,-2.49)
 (11.4,-3.12) |- (11.85,-2.49) -| (12.3,-3.12);
\foreach \x/\lab/\sty in {10.5/r/rep,11.4/b/member,12.3/d/member,13.2/a/tax,14.1/c/tax}
 \node[\sty] at (\x,-3.32) {$\lab$};
\node[sea] at (11.4,-3.97) {clade $F$};
\draw[->,ink,thick] (4.1,-1.8) -- (5.32,-1.8);
\draw[->,ink,thick] (9.1,-1.8) -- (9.65,-1.8);
\end{tikzpicture}
\caption{Grafting in Lemma~\ref{lem:graft}. The circled leaf $r$ represents
$F$ in the outer tree. Before grafting, the support $\{b,d\}$ is realised
as $\{b,c,d\}\setminus\{c\}$. Afterwards $\{b,d\}$ is itself a clade.
The observed support survives even though its explanation changes.}
\label{fig:graft}
\end{figure}

\begin{theorem}[every closed family is safe]\label{thm:safe}
If $B$ is a YES instance and $H$ is a closed laminar family of nonempty subsets of $X$, then some hierarchy containing
$H$ Dollo-covers every support.
\end{theorem}
\begin{proof}
Keep only the supports still uncovered by $H$. Corollary~\ref{cor:dichotomy}
makes each compatible with all of $H$. Take any solution and insert the members of
$H$ one by one by Lemma~\ref{lem:graft}. Previously inserted members survive by laminarity.
These remaining supports stay covered throughout, and $H$ itself now supplies all other covers.
\end{proof}

Why does this remove the need to backtrack? Suppose the input is feasible.
Our next choice might rule out the particular tree that witnessed feasibility
a moment ago. But if the enlarged family stays laminar after closure,
Theorem~\ref{thm:safe} supplies a tree containing \emph{all} our choices so
far. We can change the witness without undoing a choice.

\begin{consequence}[prescribed clades]\label{cor:seeds}
Let $K$ be any family of nonempty subsets of $X$. A solution containing $K$
exists if and only if the ordinary instance is feasible and $\cl(K)$ is laminar.
\end{consequence}
\begin{proof}
Every solution containing $K$ contains its forced consequences by
Lemma~\ref{lem:forcing}. Conversely, apply Theorem~\ref{thm:safe} to $\cl(K)$.
\end{proof}

\begin{consequence}[pairwise extension]\label{cor:pairwise}
Assume the ordinary instance is feasible. A family $K$ of nonempty subsets of $X$
occurs together in one solution if and only if every pair $F,G\in K$ occurs together
in some solution. Here $F=G$ is allowed, and each pair may have a different witness.
\end{consequence}

\begin{proof}
One direction is immediate. For the converse, observe that a forcing step uses only
one existing clade and one fixed input support. Hence
\[
  \cl(K)=\bigcup_{F\in K}\cl(\{F\}).
\]
Indeed, the right side contains $K$ and is closed, and each term is contained in
$\cl(K)$. Any two members on the right come from two seeds. A solution containing
those seeds must contain both members by Lemma~\ref{lem:forcing}. The union is
therefore laminar and the prescribed-clade test applies. Feasibility is essential
when $K$ is empty.
\end{proof}

\section{Algorithm, complexity and certificates}\label{sec:alg}

Start with the \emph{star hierarchy}, consisting of $X$ and all singletons.
At each step we propose a new clade, add all its forced consequences and
keep the result if it remains laminar. Theorem~\ref{thm:safe} tells us why
we may keep such a choice. Where should we look for one?

Imagine a binary solution extending the current hierarchy $H$. Among the clades of that solution missing from $H$, a smallest one has both children in $H$. The next lemma
shows that those children must be siblings even in $H$ itself. Thus we
need only try unions of clades with the same parent, where the parent is
the smallest strict superset in $H$.

\begin{lemma}[merge parts are siblings]\label{lem:siblings}
Let $T$ be laminar, $H\subseteq T$, and $A,B\in H$ disjoint and nonempty with $A\cup B\in T$. Then every
$P\in H$ with $A\subsetneq P$, or with $B\subsetneq P$, contains $A\cup B$. If $H$ is a hierarchy, $A$ and $B$ have
the same parent in the inclusion tree of $H$.
\end{lemma}
\begin{proof}
Suppose $A\subsetneq P$. Then $P$ and $A\cup B$ meet, so they are nested; if $A\cup B\subseteq P$ we are done.
Otherwise $P\subseteq A\cup B$, and an element of $P\setminus A$ lies in $B$. So $P$ meets $B$, and $P$ is
not inside $B$ because it contains $A$. Hence $B\subseteq P$, and $A\cup B\subseteq P$.
Exchange $A,B$ for the second implication. In a hierarchy the two parents must
therefore contain each other.
\end{proof}

\begin{algorithm}[H]
\caption{Forced-closure recognition of 1-Dollo phylogenies}\label{alg:main}
\begin{algorithmic}[1]
\Require supports $S_1,\dots,S_n\subseteq X$, optional seed clades $K$ (Section~\ref{sec:ext})
\State Deduplicate supports. Initialise $H$ with all singletons, $X$ and seeds in $K$.
\State Check laminarity, then close $H$ under forcing.
\State On a crossing pair at either stage, \Return NO with its derivation.
\State $\mathit{dead}\gets\emptyset$
\Loop
  \If{every support is Dollo-covered by $H$} \Return YES and $H$ \Comment{tree by Lemma~\ref{lem:form}}\EndIf
  \ForAll{sibling pairs $A,B$ of $H$ with $A\cup B\notin H\cup\mathit{dead}$}
     \State compute $J=\cl(H\cup\{A\cup B\})$ incrementally, stopping at the first crossing pair
     \If{no conflict occurs} $H\gets J$; \textbf{continue} the outer loop
     \Else\ $\mathit{dead}\gets\mathit{dead}\cup\{A\cup B\}$ \EndIf
  \EndFor
  \State \Return NO with certificate (Proposition~\ref{prop:cert})
\EndLoop
\end{algorithmic}
\end{algorithm}

If a node has just two children, their union is the node itself. The test
$A\cup B\notin H$ therefore skips this pair automatically.

\begin{theorem}\label{thm:main}
Algorithm~\ref{alg:main} with $K=\emptyset$ decides 1DP correctly and, on YES, returns a hierarchy from which a 1-Dollo phylogeny is read
off by Lemma~\ref{lem:form}.
\end{theorem}
\begin{proof}
YES answers are correct by Lemma~\ref{lem:form}. Every family $H$ that the algorithm holds is closed and laminar.

Suppose the instance is YES and $H$ does not cover every support. By Theorem~\ref{thm:safe}, a hierarchy $T\supseteq H$
covers all supports. At each node with more than two children, group any two under a new parent until
the tree is binary. This only adds clades and hence preserves every cover. $T\neq H$ because $H$ does not
cover all supports, so let $D$ be a smallest member of $T\setminus H$. All singletons already belong to $H$, so $|D|\ge2$.
Thus $D$ is the disjoint union $A\sqcup B$ of its two children.
Both are smaller than $D$ and therefore belong to $H$. By Lemma~\ref{lem:siblings},
$A$ and $B$ are siblings in the inclusion tree of $H$.

By Lemma~\ref{lem:forcing} applied inside $T$, every set generated while closing $H\cup\{D\}$ is a member of $T$.
So $\cl(H\cup\{D\})$ is laminar, and the loop accepts some candidate, $D$ at the latest, provided $D$ was
not rejected earlier. Indeed, an earlier family $H_0\subseteq H$ gives $\cl(H_0\cup\{D\})\subseteq\cl(H\cup\{D\})\subseteq T$,
which is also laminar. Thus $D$ could never have been rejected. The algorithm
cannot answer NO on a YES instance.

Every accepted step strictly enlarges a laminar family of at most $2m-1$ sets, so the algorithm terminates.
\end{proof}

\paragraph{One branching node suffices.}
Choose \emph{any} node $P$ of $H$ with at least three children.
They partition $P$. In a binary solution refining $H$, a clade below $P$
that meets two children must contain every child it meets, by laminarity.
We can therefore contract each child subtree to a leaf and look below $P$.
A deepest internal vertex in the resulting binary tree has two leaf children. Their union belongs to the solution and is absent from
$H$, so testing pairs at this node alone suffices. If $H$ already is binary,
no further clades can be added and failure of coverage is decisive. This optional
shortcut is independent of the implementation and the formal proof.

\begin{lemma}[monotone failure]\label{lem:mono}
$\mathcal F\subseteq\mathcal G$ implies $\cl(\mathcal F)\subseteq\cl(\mathcal G)$. Consequently, a union
rejected at some state is rejected at every later state, and each union is closed at most once during a run.
\end{lemma}
\begin{proof}
The premises of the forcing rule are monotone in the family. A crossing pair in $\cl(H_t\cup\{U\})$ persists
in $\cl(H_{t'}\cup\{U\})$ for every later $H_{t'}\supseteq H_t$. An accepted union becomes a member of $H$ and
is never a candidate again.
\end{proof}

\begin{theorem}[running time]\label{thm:time}
With $n'\le n$ distinct supports and no extra seeds, Algorithm~\ref{alg:main}
uses at most $1+\binom{2m-1}{2}$ closures. After deduplication the work is
$O(m^3(m+n'))$ operations on $m$-bit sets. Including the input, this gives
$O(mn+m^4(m+n'))$ bit operations on the data, counting array indexing and
bookkeeping on indices at unit cost.
\end{theorem}
\begin{proof}
Store the columns in a binary trie, a tree in which each successive bit
chooses the next branch. This takes $O(mn)$ bit inspections. The same
structure stores clades in at most $m$ bit inspections per lookup or insertion.
We charge a scan of $m$ bits as one set operation. Tries for the current hierarchy
need only $O(m^2)$ nodes.

For every pair $(A,B)$ tried, both $A$ and $B$ belong to the final family
because $H$ only grows. This holds even for a rejected union.
There are at most $\binom{2m-1}{2}$ such pairs and one initial closure.
Lemma~\ref{lem:mono} ensures each union is tried once. Store rejected unions
in a separate trie. To test a union, work on a copy of $H$. For each new
set, starting with the union, check it against every current member.
Stop at a crossing. Otherwise insert the set and put it in a queue.
For each set removed from the queue, scan the $n'$ supports and apply the
same insertion rule to any new consequences. The old clades already satisfy
all forcing rules. At most $2m-1$ sets can coexist, so even counting a final
conflict there are at most $2m$ insertions or failed attempts at new sets.
One trial therefore costs $O(m(m+n'))$ set operations, including the copy.
There are $O(m)$ rounds. In each, find the parent of every nonroot clade by
scanning for its smallest strict superset, then list and filter sibling pairs
in $O(m^2)$ operations. For each nonempty support $S$, try every clade
$G\supseteq S$ and look up $G\setminus S$ in the trie, also allowing the empty
difference. This costs $O(mn')$ per round and records covers for reconstruction.
Adding the trial costs and the work per round gives
\[
 O(m^2)\cdot O(m(m+n')) + O(m)\cdot O(m^2+mn')
 = O(m^3(m+n')).
\]
Even repeating the per-round work before every trial gives the same bound,
since $m^2+mn'=m(m+n')$. The bit count excludes address arithmetic.
\end{proof}

\begin{proposition}[NO certificates]\label{prop:cert}
An initial conflict has a derivation of two crossing clades from the initial
sets, possibly two seeds themselves. Otherwise a NO answer is witnessed by
\begin{itemize}
\item a closed laminar hierarchy $H$ (containing the seeds) that does not cover some support, and
\item for each sibling pair $A,B$ of $H$ with $A\cup B\notin H$, a derivation that applies the forcing
rule starting from $H\cup\{A\cup B\}$ and ends with two crossing sets.
\end{itemize}
The certificate has $O(m^3)$ sets and can be checked in polynomial time without trusting the algorithm.
\end{proposition}
\begin{proof}
Any solution respecting the seeds contains every initial consequence, ruling out
an initial conflict. In the other case keep each rejection derivation up to the first
conflict, recording only new sets. Earlier derivations remain valid from the final
family. Each has $O(m)$ steps by the $2m-1$ bound before the first conflict.
There are $O(m^2)$ final sibling pairs. Check
closedness, laminarity, the missing cover and each derivation step directly. Suppose the instance were YES. The proof
of Theorem~\ref{thm:main}, applied to this $H$, produces a sibling pair whose closure is contained in a solution, and
is therefore laminar. That contradicts the derivation for this pair.
\end{proof}

\newpage
\section{Worked examples}\label{sec:examples}

\begin{example}[six-clone panel with an obligatory loss]\label{ex:clones}
Table~\ref{tab:panel} gives six hypothetical rows from a primary tumour $P$,
metastases $E,L_1,L_2$ and relapses $R_1,R_2$. The late metastases have identical rows.
A linear tree would put the taxa in an order in which each support is a
contiguous interval \cite{feng2025dolphyin}. In such an order,
$S_d=\{L_1,L_2\}$ and its complement $S_f$ must both be consecutive, placing
$S_d$ at one end. The next two positions would have to hold $E,R_1$ for
column $b$ and $R_1,R_2$ for column $c$.
\end{example}

\begin{table}[htbp]
\centering\small
\begin{tabular}{clcccccc}
\toprule
row & clone & $a$ & $b$ & $c$ & $d$ & $e$ & $f$\\\midrule
1 & $P$ & 1&0&0&0&0&1\\ 2 & $E$ & 1&1&0&0&0&1\\ 3 & $L_1$ & 1&1&1&1&0&0\\ 4 & $L_2$ & 1&1&1&1&0&0\\
5 & $R_1$ & 1&1&1&0&1&1\\ 6 & $R_2$ & 1&0&1&0&1&1\\\bottomrule
\end{tabular}
\caption{Clonal panel of Example~\ref{ex:clones}.}\label{tab:panel}
\end{table}

\emph{Run.} The star hierarchy covers only $a$. Of the $15$ possible
first merges, \exOK{} succeed and \exFAIL{} fail within three forcing steps
(Table~\ref{tab:ex1}). Try $\{R_1,R_2\}$. Its crossing with $S_b$ forces
$M=X\setminus\{P\}$ and the existing singleton $\{R_2\}$. Then $S_f$ crosses
$M$, forcing $X$ and $\{L_1,L_2\}$.
This single merge suffices. The clades $X,\{L_1,L_2\},\{R_1,R_2\}$ cover
$a,d,e$, respectively. The remaining covers are
\[
 S_b=M\setminus\{R_2\},\qquad S_c=M\setminus\{E\},\qquad
 S_f=X\setminus\{L_1,L_2\}.
\]
\emph{Which losses are necessary?} If $S_f$ were a clade, its crossings with
$S_b$ and $S_c$ would force the incompatible loss clades $\{P,R_2\}$ and
$\{P,E\}$. Hence every solution loses $f$. Its gain must occur on $X$.
A gain clade omitting just one late metastasis would cross $S_d$, forcing
$S_f$ itself to be a clade.

To avoid losing $c$, refine $M$ by adding the clade $S_c$ (Figure~\ref{fig:ex1},
left). To avoid losing $b$, take instead the chain
$\{L_1,L_2\}\subset\{E,L_1,L_2\}\subset S_b\subset M\subset X$ and all
singletons (right). Here $S_e=M\setminus\{E,L_1,L_2\}$ and $S_c=M\setminus\{E\}$. Together the trees
show that every loss except that of $f$ can be avoided individually.
Yet $S_b$ and $S_c$ cross, so no tree can avoid both losses. This is why
pairwise extension requires a common witness for each pair.
\begin{table}[htbp]
\centering\small
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}lccccl@{}}
\toprule
Candidate & First & Second & Third & Outcome & Conflict\\\midrule
$\{R_1,R_2\}$ & $23456\,(+b)$ & $34\,(-f)$ & --- & accept & ---\\
$\{E,R_1\}$ & $23456\,(+c)$ & $256\,(+e)$ & $34\,(-f)$ & accept & ---\\
$\{E,R_2\}$ & $23456\,(+b)$ & $256\,(+e)$ & $34\,(-f)$ & accept & ---\\
$\{P,R_2\}$ & $13456\,(+c)$ & $156\,(+e)$ & $34\,(-f)$ & accept & ---\\
$\{L_1,L_2\}$ & --- & --- & --- & accept & ---\\
$\{P,E\}$ & $12345\,(+b)$ & $1234\,(-e)$ & $34\,(-f)$ & accept & ---\\\midrule
$\{L_1,R_1\}$ & $345\,(+d)$ & $356\,(+e)$ & --- & reject & $356\cross345$\\
$\{L_2,R_1\}$ & $345\,(+d)$ & $456\,(+e)$ & --- & reject & $456\cross345$\\
$\{P,R_1\}$ & $12345\,(+b)$ & $13456\,(+c)$ & --- & reject & $13456\cross12345$\\
$\{L_1,R_2\}$ & $23456\,(+b)$ & $346\,(+d)$ & $356\,(+e)$ & reject & $356\cross346$\\
$\{L_2,R_2\}$ & $23456\,(+b)$ & $346\,(+d)$ & $456\,(+e)$ & reject & $456\cross346$\\
$\{E,L_1\}$ & $23456\,(+c)$ & $234\,(+d)$ & $12356\,(+f)$ & reject & $12356\cross234$\\
$\{P,L_1\}$ & $12345\,(+b)$ & $13456\,(+c)$ & --- & reject & $13456\cross12345$\\
$\{E,L_2\}$ & $23456\,(+c)$ & $234\,(+d)$ & $12456\,(+f)$ & reject & $12456\cross234$\\
$\{P,L_2\}$ & $12345\,(+b)$ & $13456\,(+c)$ & --- & reject & $13456\cross12345$\\
\bottomrule
\end{tabular}
\caption{First-round trials in Example~\ref{ex:clones}, grouped by outcome.
Read the digits as row numbers in Table~\ref{tab:panel}:
$1=P$, $2=E$, $3=L_1$, $4=L_2$, $5=R_1$, $6=R_2$.
Each step lists one new clade with its event. For example, $23456\,(+b)$
is the gain of $b$ on $M$. Dashes indicate no further new clade or conflict.}
\label{tab:ex1}
\end{table}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.15cm,y=0.88cm,font=\small,
v/.style={circle,fill=ink,inner sep=1.5pt},
gain/.style={sea,thick}, loss/.style={ink,dash pattern=on 2pt off 1.7pt,thick},
event/.style={above,midway,font=\small,inner sep=2pt}]
\newcommand{\branch}[5]{\draw (#1,#2) -- (#1,#3);
\draw[thick,ink] (#1,#3) -- node[event] {$#5$} (#4,#3) node[v] {};}
\newcommand{\taxon}[4]{\draw (#1,#2) |- (5.60,#3) node[right] {$#4$};}
\newcommand{\stem}[2]{\node[ink] at (2.7,1.45) {#1};
\node[left] at (0,0) {$0^6$};
\draw[gain] (0,0) -- node[event] {$+a,+f$} (1.15,0) node[v] {};
\taxon{1.15}{0}{0.8}{P}
\branch{1.15}{0}{-1.8}{2.4}{#2}}
\stem{Loss-free $c$}{+b}
\taxon{2.4}{-1.8}{-0.45}{E}
\branch{2.4}{-1.8}{-3.15}{3.15}{+c}
\branch{3.15}{-3.15}{-2.2}{4.45}{+d,-f}
\branch{3.15}{-3.15}{-4.2}{4.45}{+e}
\taxon{4.45}{-2.2}{-1.6}{L_1}
\taxon{4.45}{-2.2}{-2.8}{L_2}
\taxon{4.45}{-4.2}{-3.6}{R_1}
\draw[loss] (4.45,-4.2) -- (4.45,-4.85);
\draw[loss] (4.45,-4.85) -- node[below,midway] {$-b$} (5.60,-4.85) node[right] {$R_2$};
\begin{scope}[xshift=8.0cm]
\stem{Loss-free $b$}{+c,+e}
\taxon{2.4}{-1.8}{-0.45}{R_2}
\branch{2.4}{-1.8}{-2.8}{3.15}{+b}
\taxon{3.15}{-2.8}{-1.6}{R_1}
\draw[loss] (3.15,-2.8) -- (3.15,-3.7);
\draw[loss] (3.15,-3.7) -- node[event] {$-e$} (3.85,-3.7) node[v] {};
\draw[loss] (3.85,-3.7) -- (3.85,-2.8);
\draw[loss] (3.85,-2.8) -- node[event] {$-c$} (5.60,-2.8) node[right] {$E$};
\draw (3.85,-3.7) -- (3.85,-4.55);
\draw[thick,ink] (3.85,-4.55) -- node[below,midway] {$+d,-f$} (5.05,-4.55) node[v] {};
\taxon{5.05}{-4.55}{-3.95}{L_1}
\taxon{5.05}{-4.55}{-5.15}{L_2}
\end{scope}
\end{tikzpicture}
\caption{Two explanations of the same six rows. Read from left to right.
A plus sign marks a gain and a minus sign a loss. Dashed edges carry a loss only. We omit the extra leaf copies
described in Section~1. Both trees lose $f$ on the
branch leading to $L_1,L_2$. The left tree also loses $b$. The right tree also loses $c$ and $e$.}
\label{fig:ex1}
\end{figure}
\begin{example}[human-checkable refutations]\label{ex:no}
Take the published $4\times4$ instance \cite{feng2025dolphyin}, whose supports $\{3,4\},\{2,4\},\{1,3\},\{1,2\}$
form a $4$-cycle on the taxa. Every binary refinement has a cherry, a pair of sibling leaves.
Ruling out all cherries therefore gives a first-round certificate
of the kind in Proposition~\ref{prop:cert}. For each of the
six pairs, two supports that cross it force two $3$-element gain clades, and these cross each other; for
the cherry $\{1,2\}$ they are $\{1,2,4\}$ and $\{1,2,3\}$.

For five taxa write $134$ for $\{1,3,4\}$, and similarly for other sets.
Consider the four supports $134,45,35,25$. This instance contains no four-cycle
of two-element supports. Deleting any one row or column makes it feasible,
as can be checked by enumeration. Yet every possible cherry leads to a
contradiction (Table~\ref{tab:ex2}). For example, the cherry $13$ crosses
$35$, forcing $135$. That clade crosses both $134$ and $25$, forcing
$1345$ and $1235$. The last two sets cross. The ten rows replace a search
through $105$ binary trees or $2^{11}$ loss completions.
\end{example}

\begin{table}[htbp]
\centering\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}ccccc@{}}
\toprule
Cherry & First support & Clade $F$ & Supports crossing $F$ & Forced crossing gains\\\midrule
$12$ & --- & $12$ & $134,\ 25$ & $1234\cross125$\\
$13$ & $35$ & $135$ & $134,\ 25$ & $1345\cross1235$\\
$14$ & $45$ & $145$ & $134,\ 25$ & $1345\cross1245$\\
$15$ & --- & $15$ & $45,\ 35$ & $145\cross135$\\
$23$ & --- & $23$ & $134,\ 35$ & $1234\cross235$\\
$24$ & --- & $24$ & $134,\ 45$ & $1234\cross245$\\
$25$ & --- & $25$ & $45,\ 35$ & $245\cross235$\\
$34$ & $45$ & $345$ & $134,\ 25$ & $1345\cross2345$\\
$35$ & --- & $35$ & $45,\ 25$ & $345\cross235$\\
$45$ & --- & $45$ & $35,\ 25$ & $345\cross245$\\
\bottomrule
\end{tabular}
\caption{Refuting every cherry in Example~\ref{ex:no}. Start with the cherry
and take its union with the first support, if present, to obtain $F$. Union
with each of the next two supports forces the incompatible clades at right.}
\label{tab:ex2}
\end{table}

\FloatBarrier
\section{Prescribed clades, mixed characters and loss queries}\label{sec:ext}

\paragraph{Seeds: root-active and non-losable characters.}
A \emph{seed} is a nonempty set of taxa required to be a clade.
A character that can be gained but never lost requires $S_c$ as a seed.
A character present at the root that can be lost at most once requires
$X\setminus S_c$ instead. An empty set in either construction means the
character never changes, so no seed is needed. We remove these columns
from the ordinary support list and collect their seeds in $K$.

Corollary~\ref{cor:seeds} explains why Algorithm~\ref{alg:main} can start
with $K$ alongside $X$ and the singletons. Every subsequent merge retains
these clades.
Reading and deduplicating $k$ separately supplied seeds takes $O(mk)$
bit inspections. Even before the first merge, two crossing seeds suffice
to rule out a solution.

\paragraph{Mixed panels.}
One tree may carry columns of four types: perfect characters (P, at most one
gain and no loss), root-active characters (R, loss only, at most once), ordinary
1-Dollo characters (D), and parallel characters (S, at most two gains without loss).
A type-S support has the form $A\sqcup B$ for clades $A,B$, either of which may
also be empty. The two gains must lie on separate branches, since a
second gain below the first would require an intervening loss.

\begin{theorem}\label{thm:mixed}
For a matrix whose columns carry types in $\{P,R,D,S\}$, deciding whether one rooted tree realises every
column under its type takes the time of Theorem~\ref{thm:time}. Deduplicate by
(type, support), giving at most $4n'$ distinct pairs. Use $S_c$ and $X\setminus S_c$ as seeds for types
P and R, the rule of Lemma~\ref{lem:forcing} for type D, and for type S the rule
$S\cross F\Rightarrow S\cap F,\ S\setminus F\in H$.
\end{theorem}
\begin{proof}
The type-S rule is sound. If $S=A\sqcup B$ with $A,B$ compatible with $F$ and $S\cross F$, then neither part
contains $F$ because $F\not\subseteq S$. Thus each part lies inside $F$
or misses it. Since $S\cap F$ and $S\setminus F$ are both nonempty, one
part must lie inside and the other outside. Hence $S\cap F$ and
$S\setminus F$ are the two parts. Grafting preserves unions, since $\inn$ and $\out$ distribute over $\cup$,
just as it preserves differences. Corollary~\ref{cor:dichotomy}, Theorems~\ref{thm:safe} and~\ref{thm:main} and
Lemmas~\ref{lem:siblings} and~\ref{lem:mono} use the cover type of each character only through these two facts.
To test a nonempty type-S support, scan the clades $A\subseteq S$ and look up
$S\setminus A$, accepting an empty remainder as well. This costs $O(m)$ set
operations per support per round, as for type D.
\end{proof}

\begin{remark}[why two-gain and one-loss characters behave alike]\label{rem:reroot}
Attach an all-zero leaf to the root and forget the edge directions.
Cut the two edges on which a character changes. This leaves three connected
components, with one between the other two. For type D the root leaf lies
in an outer component and the states run $0,1,0$ across the three pieces.
For type S the root leaf lies in the middle and the states run $1,0,1$.

Choose a new root. To give it state zero, complement every column that
has state one there. For a two-change character this exchanges types D
and S exactly when we complement its column. A history with at most one
change satisfies either rule.
\end{remark}

\paragraph{Obligatory losses on feasible panels.}
On a feasible ordinary panel, a type-D column with nonempty support $S_c$
can avoid loss exactly when some solution contains $S_c$. The prescribed-clade
test in Corollary~\ref{cor:seeds} reduces this to a single closure starting
from $\{S_c\}$. A conflict means the loss is obligatory. Start each test afresh,
since clades in one reconstructed tree need not be forced. Empty columns require
no event. Thus after recognition, \emph{all} such queries together cost
$O(n'm(m+n'))$ further set operations by the queue analysis of Theorem~\ref{thm:time}.
These tests are individual: their successful witnesses may be different trees.
For a group of columns, simultaneous avoidance is equivalent to individual and pairwise avoidance,
 by Corollary~\ref{cor:pairwise} applied to their nonempty supports.

\paragraph{Finding a minimal conflict.}
Try removing each column once and keep a deletion if the panel remains
infeasible. A column needed for infeasibility stays necessary, since deleting
columns preserves feasibility. After at most $n$ tests the conflict is
inclusion-minimal, though a smaller conflict may exist. Proposition~\ref{prop:cert}
certifies the one found.
\paragraph{Which clades are unavoidable?}
Asking whether a clade occurs in \emph{every} solution is different from
asking whether it can occur in one. Initial closure alone cannot find all unavoidable clades. On four taxa with supports
$12,24,14,134$ (digits denote taxa), the first three supports force $124$. The fourth simply ensures that taxon $3$ occurs in a support.
Indeed, take the smallest clade containing $1,2,4$. If it contains $3$, its children
partition the three marked taxa across at least two blocks. For each pair in
different blocks, its gain must be this whole clade and its loss the complement of
the pair. Two such complements cross at $3$, an impossibility. The hierarchy with
$124$, $X$ and the singletons works. Initial closure without seeds still adds
nothing. We leave general clade omission queries aside.

\section{Formal verification and experiments}\label{sec:exp}

\paragraph{Lean~4.}
The \href{https://github.com/lixiviant-ai/palomar-one-dollo/tree/ce0177d311e37116aa130025fd8bce70b4715a0f}{Lean~4.35 sources (\texttt{ce0177d311e3})} include
\texttt{cached\_phylogeny} (Table~\ref{tab:lean}). For a complete matrix with $m>0$,
the search returns the clades of an explaining tree or excludes every tree.
In the latter case Lean proves that a refutation exists. Each trace has at most
$2m$ steps and can be checked without the search history. The tree stores each
leaf's parent. Rows sharing a parent retain distinct implicit leaf edges
and singleton clades.

The basic search tries disjoint pairs with new unions. The cached search tries
siblings and remembers attempted unions. Both use classical choice on finite sets.
Each loop has a step budget (\emph{fuel}). A step adds a clade, processes a new
clade or records a new union. Bounds on these counts ensure that the budgets suffice.

The cached search charges one unit per closure and counts full scans of
the current clades and supports in the worklist, even if a conflict could
stop a scan early. With $b=2m-1$, each trial costs at most
$(b+1)(b+n')$ such checks. Theorem~\ref{thm:time} accounts separately for
finding siblings, testing coverage, copying sets and implementing the tries.
The mixed-panel time bound and Remark~\ref{rem:reroot} are also proved on paper. The experiments use a separate implementation.

For Corollary~\ref{cor:pairwise}, Lean collects, for each seed $F$,
the nonempty subsets of $X$ present in every laminar cover containing $F$.
Each collection is closed by Lemma~\ref{lem:forcing}. Any two sets coexist
in a witness for their seeds, so the union is laminar and
Theorem~\ref{thm:safe} applies. Only the proof quantifies over covers.
The algorithm generates clades by forcing and merging.

\begin{table}[htbp]
\centering\small
\renewcommand{\arraystretch}{1.09}
\begin{tabularx}{\textwidth}{@{}l>{\raggedright\arraybackslash}X@{}}
\toprule
Lean declaration & What is machine-checked \\\midrule
\texttt{tree\_clades\_iff} & Lemma~\ref{lem:form} for a specified hierarchy, with unchanged leaf edges.\\
\texttt{crossed\_support\_forces} & Both forced clades belong to every covering family containing $F$.\\
\texttt{crossed\_events\_unique} & A crossing determines the gain and loss clades uniquely.\\
\texttt{closed\_family\_safe} & On feasible inputs every closed laminar family of nonempty sets extends to a cover.\\
\texttt{seed\_extension\_iff} & A seed family extends exactly when the input is feasible and seed closure succeeds.\\
\texttt{pairwise\_extension\_iff} & Individual and pairwise extension suffice on feasible inputs.\\
\texttt{merge\_parts\_are\_siblings} & Every strict upper bound of either part contains their union.\\
\texttt{one\_dollo\_decision} & Acceptance is equivalent to existence of a realising hierarchy.\\
\texttt{matrix\_reconstruction} & The uncached search recovers a hierarchy or proves none exists.\\
\texttt{tree\_reconstruction} & For $m>0$ this also certifies the answer in terms of edge changes.\\
\texttt{laminar\_card\_sharp} & At most $b$ nonempty clades for $m>0$.\\
\texttt{candidate\_card\_bound} & At most $b^2$ ordered candidate pairs per state.\\
\texttt{polynomial\_fuel\_bound} & The basic loop budget satisfies $m(m+1)+1\le(m+1)^2$.\\
\texttt{cached\_recognition} & Correctness, at most $\binom b2$ trials and a bound on total scan charges.\\
\texttt{refutation\_iff} & Infeasibility with prescribed clades is equivalent to a refutation with at most $2m$ steps per trace, starting with all singletons present.\\
\texttt{cached\_phylogeny} & Success gives the clades of an explaining tree. Failure implies that no tree explains the matrix and a refutation exists.\\
\texttt{mixed\_decision} & Recognition for all four support rules on one hierarchy.\\
\texttt{mixed\_tree\_decision} & The same decision characterises a common tree with the prescribed edge rules.\\
\texttt{loss\_avoidance} & On feasible inputs, closure tests whether a nonempty support can be a clade.\\
\texttt{tree\_loss\_avoidance} & The test characterises avoidance of an actual loss edge.\\
\texttt{tree\_pairwise\_avoidance} & On feasible inputs, individual and pairwise tests suffice for joint avoidance.\\
\texttt{minimal\_conflict} & One deletion pass finds an inclusion-minimal infeasible support family.\\
\bottomrule
\end{tabularx}
\caption{Formal scope in Lean~4.35, namespace \texttt{Persistent}. Tree statements assume $m>0$. The hierarchy model also admits the empty universe.}\label{tab:lean}
\end{table}
\paragraph{Exact cross-validation.}
We compared the implementation with enumeration of binary hierarchies and an
SMT encoding of the gain/loss completion problem in Z3. The exhaustive row
ranges over all families of nonempty supports, including the empty family.
Table~\ref{tab:val} reports \valTotal{} checks, including regression tests and
queries. We found no disagreement after correcting a bug in the mixed-panel
reference test that rejected type-P columns with empty support.

\begin{table}[!htbp]
\centering\footnotesize
\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{2.5cm}>{\raggedright\arraybackslash}p{3.2cm}rrr@{}}
\toprule
setting & instances & reference & decisions & NO & disagr.\\\midrule
1-Dollo, exhaustive, $m\le 4$ & all families & tree enumeration & 32,906 & 5,120 & 0\\
1-Dollo, random/near-boundary, $m=5$--$7$ & random & tree enum.\ (+ SMT on 10\%) & 9,100 & 1,373 & 0\\
1-Dollo, $m=8$--$12$ & planted, flipped, extra column, random & SMT completion & 1,200 & 305 & 0\\
seeded (root-active, non-losable), $m\le 6$ & random & tree enum.\ with seeds & 64,696 & 26,895 & 0\\
optimised vs.\ reference engine, $m\le 7$ & random & reference + certificate replay & 7,900 & --- & 0\\
mixed types P/R/D/S, $m\le 7$ & planted, perturbed, random & tree enum.\ (brute-force covers) & 5,600 & 1,126 & 0\\
obligatory-loss query, $m\le 6$ & random YES & tree enum.\ with seed & 3,771 & 750$^\ast$ & 0\\
conflict cores, $m\le 6$ & random NO & tree enum.\ (minimality) & 66 & 66 & 0\\
\bottomrule
\end{tabularx}
\caption{Cross-validation against exact oracles. $^\ast$For the query row, the NO column counts characters
whose loss is obligatory. The dash marks a comparison for which no separate NO count is reported.
Total of \valTotal{} decisions.}\label{tab:val}
\end{table}

\paragraph{Scaling.}
Table~\ref{tab:scale} reports a pure-Python implementation on \gridRuns{} synthetic panels.
The grid covers $m\le256$ taxa, $n\le1024$ characters and loss rates $0.1,0.3,0.5$. One third of the panels come from planted trees (YES), one third embed the
$5\times4$ obstruction (NO), and the remaining third differ from a planted
panel in one entry. This change may preserve or destroy feasibility.
All witnesses and certificates were replayed. The slowest run took \gridMax{}\,s on a desktop
shared with other jobs.

For $m=256$ and $n=1024$, the median was $2{,}041$ closures, compared with
a median of $7{,}903{,}668$ pairs counted across rounds before filtering.
The latter count sums all unordered pairs in each current hierarchy
$H_t$, including repetitions, before the sibling and rejection tests. Table~\ref{tab:h2h} compares forced
closure with the Z3 completion oracle at $n=2m$. From $m=6$ to $m=16$ the median Z3 time grows about 25-fold, to several seconds, while the
median time for forced closure rises from $0.2$ to $1.4$\,ms. The two agree on every instance.

\begin{table}[!htbp]
\centering\footnotesize
\renewcommand{\arraystretch}{1.03}
\setlength{\tabcolsep}{2.7pt}
\begin{tabular}{rrrrrrrrrrr}
\toprule
$m$ & $n$ & runs & Y/N & med.\ $n'$ & med.\ closures & max closures & $2m^2$ & med.\ $\sum_t\binom{|H_t|}{2}$ & med.\ s & p95 s\\\midrule
8 & 64 & 27 & 18/9 & 13 & 12 & 27 & 128 & 172 & 0.000 & 0.001\\
8 & 256 & 27 & 13/14 & 24 & 27 & 29 & 128 & 91 & 0.001 & 0.002\\
8 & 1024 & 27 & 13/14 & 36 & 22 & 29 & 128 & 127 & 0.001 & 0.002\\
16 & 64 & 27 & 13/14 & 27 & 36 & 123 & 512 & 1,255 & 0.002 & 0.008\\
16 & 256 & 27 & 13/14 & 48 & 46 & 121 & 512 & 955 & 0.002 & 0.007\\
16 & 1024 & 27 & 15/12 & 74 & 37 & 121 & 512 & 812 & 0.002 & 0.007\\
32 & 64 & 27 & 15/12 & 41 & 57 & 243 & 2,048 & 14,971 & 0.006 & 0.014\\
32 & 256 & 27 & 12/15 & 79 & 93 & 475 & 2,048 & 10,947 & 0.010 & 0.044\\
32 & 1024 & 27 & 12/15 & 152 & 63 & 497 & 2,048 & 4,597 & 0.008 & 0.041\\
64 & 64 & 27 & 16/11 & 49 & 143 & 754 & 8,192 & 146,751 & 0.034 & 0.092\\
64 & 256 & 27 & 13/14 & 115 & 205 & 1473 & 8,192 & 113,331 & 0.045 & 0.167\\
64 & 1024 & 27 & 10/17 & 232 & 254 & 1995 & 8,192 & 60,575 & 0.042 & 0.250\\
128 & 64 & 27 & 16/11 & 56 & 190 & 1333 & 32,768 & 1,622,446 & 0.280 & 0.420\\
128 & 256 & 27 & 11/16 & 163 & 492 & 3170 & 32,768 & 1,061,617 & 0.248 & 0.788\\
128 & 1024 & 27 & 10/17 & 327 & 589 & 7977 & 32,768 & 848,839 & 0.331 & 2.800\\
256 & 64 & 27 & 17/10 & 61 & 300 & 8523 & 131,072 & 15,557,379 & 2.607 & 5.925\\
256 & 256 & 27 & 14/13 & 194 & 1000 & 5703 & 131,072 & 10,314,648 & 2.315 & 3.839\\
256 & 1024 & 27 & 10/17 & 476 & 2041 & 17087 & 131,072 & 7,903,668 & 2.270 & 9.195\\
\bottomrule
\end{tabular}
\caption{Synthetic panels. Each row combines three loss rates, three panel types
and three repetitions. Times are in seconds, rounded to the nearest millisecond.
The column $2m^2$ bounds $1+\binom{2m-1}{2}$.}\label{tab:scale}
\end{table}

\begin{table}[!htbp]
\centering\footnotesize
\begin{tabular}{rrrrrrrrrr}
\toprule
$m$ & $n$ & runs & Y/N & engine med.\ ms & engine max ms & Z3 med.\ s & Z3 max s & Z3 timeouts & disagr.\\\midrule
6 & 12 & 9 & 6/3 & 0.2 & 0.3 & 0.20 & 0.38 & 0 & 0\\
8 & 16 & 9 & 6/3 & 0.3 & 0.5 & 0.48 & 1.41 & 0 & 0\\
10 & 20 & 9 & 5/4 & 0.4 & 1.3 & 1.50 & 2.41 & 0 & 0\\
12 & 24 & 9 & 5/4 & 0.6 & 3.1 & 1.90 & 4.52 & 0 & 0\\
14 & 28 & 9 & 6/3 & 0.8 & 1.3 & 4.10 & 5.76 & 0 & 0\\
16 & 32 & 9 & 6/3 & 1.4 & 2.6 & 4.91 & 8.83 & 0 & 0\\
\bottomrule
\end{tabular}
\caption{Forced-closure engine against the Z3 completion oracle (timeout 120\,s per instance).}\label{tab:h2h}
\end{table}

\FloatBarrier
\section{Comparison with earlier algorithms}\label{sec:related}

\begin{table}[H]
\centering\small
\renewcommand{\arraystretch}{1.24}
\begin{tabularx}{\textwidth}{@{}l>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X@{}}
\toprule
& Feng--El-Kebir \cite{feng2025dolphyin} & Bonizzoni et al.\ \cite{bonizzoni2016pp} & this paper\\\midrule
input & complete binary matrix, all-zero root & binary matrix and a set $\mathcal A$ of root-active characters & complete binary matrix; seeds for $\mathcal A$\\
taxa & leaves & node labels & distinct leaves (equivalent)\\
method & consecutive ones for linear trees, exponential branching search & red--black graphs, maximal-character skeletons, safe species & forced-clade closure and grafting\\
claim & linear case polynomial; general case open & polynomial & polynomial, $O(m^3(m+n'))$ set operations; NO certificates; Lean-checked core\\\bottomrule
\end{tabularx}
\caption{Formulations and claims. With $\mathcal A=\emptyset$ the problems coincide: an internal species node
can be given a pendant leaf with the same genotype.}\label{tab:lit}
\end{table}

The polynomial-time claim of \cite{bonizzoni2016pp} predates this work.
That approach transforms a red--black graph and selects safe species.
Here the objects we keep are clades of the eventual tree. A rejected merge
therefore has a direct explanation in the same language, namely two
incompatible clades forced by the trial. Our proof is independent of
\cite{bonizzoni2016pp} and does not assess its correctness. Table~\ref{tab:lit} compares the formulations.
The clade algorithm includes maximal incidence graphs \cite{bonizzoni2025maximal}
and edgeless conflict graphs \cite{bonizzoni2014constrained} as special inputs.
It allows branching, so it does not test linearity. Methods for noisy data
such as \cite{elkebir2018sphyr} address a different inference problem.

\section{Scope and consequences}

A loss in one reconstructed tumour history need not be forced by the
observations. In Figure~\ref{fig:ex1}, the two trees disagree about losses
of $b$ and $c$, but every possible tree loses $f$. Once feasibility is
known, closing the observed support alone tests whether that character
can avoid loss. The answer is independent of which tree we found first.

Our results concern complete binary observations under the stated event rules.
They do not address missing data, bulk variant frequencies, false-negative minimisation
(NP-hard even for linear trees \cite{feng2025dolphyin}) or fixed loss budgets above one
(reported NP-complete in \cite{bonizzoni2016pp}). A NO answer cannot distinguish
observation error from a violation of the model.

\paragraph{Authorship and AI use.}
The author directed the research. GPT-6.3 Astra and Gemini Neon assisted with the
proofs, Lean formalisation, experiments, writing and revision. The statements have not undergone
independent human review.

\ifx\PalomarID\empty\else
\paragraph{Formal record.} Palomar identifier \PalomarID.
\fi

\end{document}